\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\definecolor{ink}{HTML}{143B50}
\definecolor{teal}{HTML}{006862}
\hypersetup{pdftitle={Depth loss in the Brenner--Silvanus And-Or path algorithm},
pdfauthor={Daniel Cahill (research direction) and OpenAI Codex (proof and manuscript)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sect}[2]{\par\medskip\noindent{\large\bfseries\color{ink}#1\quad #2}\par\nobreak\smallskip}
\newcommand{\opt}{\operatorname{OPT}}
\newcommand{\dm}{d_{\min}}
\newcommand{\A}{\mathbin{\wedge}}
\newcommand{\V}{\mathbin{\vee}}
\begin{document}
\noindent{\color{ink}\huge\bfseries Depth loss in the Brenner--Silvanus\\[3pt] And--Or path algorithm\par}
\medskip
\noindent Daniel Cahill \quad\textit{Research direction}\hfill 28 December 2026\\
\noindent\small Proof and manuscript developed by OpenAI Codex\par\normalsize
\medskip
\noindent\textbf{Abstract.}
Brenner and Silvanus conjectured that their recursive algorithm always minimizes the depth of a binary And--Or path circuit. Its first failure occurs at six inputs. The maximal admissible prefix has length five, forcing depth four, while a split after three inputs gives the optimal depth three. We also show that the algorithm loses at least one level on \emph{every sufficiently long path}. The proof identifies the exact depth of the printed rule and gives circuits of depth at most $d$ supporting at least $(4-o(1))2^d/d$ alternating inputs. We give explicit examples beyond the range of the published comparison. A Lean~4 proof certifies the counterexample, including optimality against circuits with unrestricted sharing.

\sect{1}{The problem and the claim}
A primary input has depth zero. Each gate is a binary AND or OR with depth one more than the maximum depth of its two arguments. Wires can fan out freely. The depth of a circuit is its output depth after deleting unused gates. Unfolding a shared gate into copies preserves depth by induction in topological order. Thus formulas and directed acyclic circuits have the same minimum depth for a single output.

For distinct inputs $t=(t_0,\ldots,t_{m-1})$, put $g(t_0)=g^*(t_0)=t_0$ and, for $m>1$, put
\[
 g(t)=t_0\A g^*(t_1,\ldots,t_{m-1}),\qquad
 g^*(t)=t_0\V g(t_1,\ldots,t_{m-1}).
\]
Swapping AND and OR exchanges the problems without changing depth. These paths arise in carry computation. Let $\opt(m)$ be the minimum depth for $g$ and let $D(m)$ be the depth returned by Algorithm 3.1 of Brenner and Silvanus~\cite{BS,pre} with no symmetric inputs.

\smallskip
\noindent\textbf{Published conjecture.}
Immediately after Corollary 3.14 in \cite[Sec.~3.2]{BS}, the authors report agreement with an exact algorithm through 109 inputs and write “In fact, we conjecture that our results are always depth-optimum.” The conclusion explicitly names Algorithm 3.1. In the problem of \cite[Def.~1.1]{pre}, the assertion is $D(m)=\opt(m)$ for every integer $m\ge2$.

\begin{theorem}\label{main}
The first exception is $D(6)=4>3=\opt(6)$. Moreover $D(m)>\opt(m)$ whenever $116\le m\le123$, and for all sufficiently large $m$.
\end{theorem}
\noindent The comparison concerns the stated split rule. A numerical guarantee alone could overestimate the depth actually returned. We show that its threshold is attained by following the recursive calls on the first part of the path. The six-input optimum was already known~\cite[Table~3]{exact}. The issue is whether this particular algorithm realizes it.

\newpage
\sect{2}{The split and the six-input obstruction}
For $n$ additional inputs $s$ let $f(s,t)=(\bigwedge s)\A g(t)$, with the empty conjunction omitted. Its dual $f^*$ has an outer disjunction. For an odd $1\le k<m$, write $p=t_{<k}$, $u=t_{\ge k}$ and $\widehat p=(t_1,t_3,\ldots,t_{k-2})$. The alternating split of \cite[Prop.~2.5]{pre}, following Grinchuk~\cite{gr}, is
\begin{equation}\label{split}
 f(s,t)= f(s,p)\A f^*(\widehat p,u).
\end{equation}
For $k=1$ this is the definition. Increasing the prefix by two positions follows inductively by stripping the first two variables and distributing $t_1\V(X\A Y)=(t_1\V X)\A(t_1\V Y)$. The second factor accumulates exactly the odd positions. Any variable appearing in both factors denotes the same wire.

\noindent\textbf{The printed rule.}
With $a=1999/1000$, Definitions 3.2--3.3 of \cite{BS} set
\begin{equation}\label{threshold}
 \mu(d,n)=2+a\,\frac{2^d-n-2}{d},\qquad
 \dm(n,m)=\min\{d\ge1:m\le\mu(d,n)\}.
\end{equation}
For $m\le2$ use an optimum conjunction. Otherwise set $d=\dm(n,m)$. For $d\le3$ use the small circuits in lines 4--8. For $d\ge4$ put $N=2^{d-1}$.
If $n\ge N$, separate a balanced conjunction of $N$ symmetric inputs. Otherwise, if $m\le\mu(d-1,0)$, separate all $n$ symmetric inputs. In each case AND the result with a recursive call on the rest. In the remaining case use \eqref{split} recursively, with the \emph{largest odd} $k<m$ satisfying $k\le\mu(d-1,n)$. This last choice is line 18 of \cite[p.~13]{pre}.

\noindent\textbf{Execution at six.}
The first four thresholds $\mu(d,0)$ are $2,3.999,5.998,8.9965$. Thus $d=4$, neither symmetric branch applies, and $k=5$. The algorithm returns
\[
 g(t_0,\ldots,t_4)\ \A\ (t_1\V t_3\V t_5).
\]
The five-input child in Figure 4(b), with its optional symmetric input omitted, is
\[
 [t_0\A(t_1\V t_2)]\A[(t_1\V t_3)\V t_4].
\]
The two children of the final AND have depths three and two by Figure 4(b) and line 2. Every input of the five-variable path is essential. To expose variable $i$, set all earlier variables to the neutral values of their operations and the entire suffix to the neutral value at $i$ (no suffix is needed for the last variable). A depth-$h$ gate depends on at most $2^h$ inputs because its support lies in the union of the two child supports. Thus no implementation of the left child can save a level, even with sharing.

Instead choose $k=3$. Factoring the second child in \eqref{split} gives
\begin{equation}\label{six}
 \underbrace{[t_0\A(t_1\V t_2)]}_{\text{depth 2}}
 \ \A\ \underbrace{[(t_1\V t_3)\V(t_4\A t_5)]}_{\text{depth 2}} .
\end{equation}
All six variables are essential, so depth three is optimal. For $m=2,3,5$ the small circuits attain the support bound. At $m=4$, depth two would force two disjoint input pairs below the root. Setting $t_0=0$ forces zero, so both gates above it must be AND. Its paired variable would also force zero on its own, which no other variable does. The printed depth three is therefore optimal for four inputs as well.

\newpage
\sect{3}{How the split controls capacity}
Call $L_d(n)$ a sufficient capacity when every positive integer $m\le L_d(n)$, for $0\le n<2^d$, admits depth at most $d$ for $f(s,t)$. We use two different sequences of the form
\[
 L_d(n)=2+\frac{4(2^d-n-2)}{s_d},\qquad s_d\ge6\quad(d\ge3).
\]
Here $s_d$ is a scalar, separate from the input list $s$. We keep track of the rounding loss from choosing an odd prefix.

\begin{lemma}\label{step}
Let $t\ge3$ be a depth index, $N=2^t$, $s=s_t$, $v=s_{t+1}=s+b$ with $b>0$. Suppose $L_t$ is sufficient and
\begin{equation}\label{criterion}
 (N+r)b/v-2r/s\ \ge\ 3/2\qquad(-1\le r\le N-2).
\end{equation}
Then $L_{t+1}$ is sufficient, using the symmetric and maximal odd splits of Section 2 with $L_t$ in place of $\mu(t,\cdot)$ at this level.
\end{lemma}
\begin{proof}
For $m\le2$ we have $n+m\le2N$ by the capacity condition, so use a conjunction. Henceforth $m\ge3$ and $2N-n-2>0$. If $n\ge N$, peel $N$ inputs. The remaining call fits since $L_t(n-N)\ge L_{t+1}(n)$. If $n<N$ and $m\le L_t(0)$, peel all symmetric inputs, omitting the join if $n=0$.

Otherwise let $r=N-n-2$ and let $k$ be the greatest odd integer at most $L_t(n)$. We have $L_t(n)\ge2-4/s>1$ and $k\le L_t(0)<\min(m,N)$, the latter since $N\ge8$ and $s\ge6$. Thus $q=(k-1)/2$ satisfies $0\le q<N$. The left call fits. For the right call, use $k>L_t(n)-2=4r/s$ and $s/4-1/2>0$ to obtain
\begin{align*}
 \tfrac{s}{4}\bigl(k+L_t(q)-L_{t+1}(n)\bigr)
 &= (s/4-1/2)k + N-3/2-s(N+r)/v\\
 &> (N+r)b/v - 2r/s -3/2 \ \ge\ 0 .
\end{align*}
Therefore $m-k\le L_t(q)$. Dualize the right circuit and add one gate.
\end{proof}

\begin{lemma}\label{actual}
For every $m\ge2$ the printed algorithm has $D(m)=\dm(0,m)$.
\end{lemma}
\begin{proof}
For the upper bound put $s_t=4t/a$, so $L_t(n)=\mu(t,n)$. The left side of \eqref{criterion} is $(N+r)/(t+1)-ar/(2t)$. This is affine in $r$. At $r=-1$ it exceeds $(2^t-1)/(t+1)\ge7/4$. At $r=N-2$ it is at least
\[
 \frac{2N-2}{t+1}-\frac{N-2}{t}
 =\frac{(t-1)2^t+2}{t(t+1)}\ \ge\ \frac32 .
\]
The final inequality holds with equality at $t=3$. The numerator more than doubles at each step, while the denominator grows by a factor at most $5/3$. Thus Lemma~\ref{step} applies.

\newpage
For clarity, the upper bound applies to each recursive call even though it recomputes its own $\dm$. For $m\ge3$ put $d=\dm(n,m)$. Then $n<2^d-2$. If $d\le3$, the possibilities at depth three are $m=3,4,5$ with respectively $n\le4,2,1$. For $m=3$ combine the conjunction of at most four symmetric inputs with $t_0\A(t_1\V t_2)$. For $m=4,5$ use Figure 4 of \cite{pre}. At depth two only $(n,m)=(0,3)$ occurs. For $d\ge4$, Lemma~\ref{step} ensures each recursive call fits its budget $d-1$. Calls with $m\le2$ use balanced trees. All others recompute a minimum at most $d-1$, so induction proves the upper bound.

For the converse put $U_t=\mu(t,0)$. These values increase strictly. For $t\ge4$,
\[
 U_t-U_{t-1}=a\frac{(t-2)2^{t-1}+2}{t(t-1)}>2,
\]
using $2^{t-1}\ge2t$. If $d=\dm(0,m)\ge4$, the algorithm must split since $m>U_{d-1}$. Its left prefix has length $k$ with $U_{d-1}-2<k\le U_{d-1}$. For $d\ge5$ this implies $k>U_{d-2}$. For $d=4$ we have $k=5>U_2$. Thus the left call has minimum exactly $d-1$. Repeating forces one gate per step down to the depth-three base. The smaller cases are immediate from the small circuits. This proves equality.
\end{proof}

\sect{4}{A larger sufficient capacity}
Set
\begin{equation}\label{new}
 s_3=6,\qquad s_{d+1}=s_d+1+8/s_d,\qquad
 H_d(n)=2+\frac{4(2^d-n-2)}{s_d}.
\end{equation}
\begin{theorem}\label{capacity}
For all integers $d\ge3$, $0\le n<2^d$ and $1\le m\le H_d(n)$, the extended path with $n$ symmetric and $m$ alternating inputs has a binary AND--OR circuit of depth at most $d$.
\end{theorem}
\begin{proof}
At depth three, $\lfloor H_3(n)\rfloor$ for $n=0,\ldots,7$ is respectively $6,5,4,4,3,2,2,1$. Use an ordinary conjunction when $m\le2$, and the depth-three construction above for $m=3$. For $m=4$ combine the conjunction of $s$ and $t_0$ with $t_1\V(t_2\A t_3)$, permitting $n\le3$. For $m=5$ use
\[
 [(\textstyle\bigwedge s)\A t_0\A(t_1\V t_2)]\A[(t_1\V t_3)\V t_4],
\]
grouping $t_0$ with the optional symmetric input. For $m=6$ use \eqref{six}.

For the induction use the notation of Lemma~\ref{step} with $b=1+8/s$. We have $s^2\le5N$, initially $36\le40$, since $v/s=1+1/s+8/s^2\le25/18<\sqrt 2$. The coefficient of $r$ in \eqref{criterion} is $(6-s-16/s)/(sv)<0$.
\newpage
The left side therefore exceeds its value at $r=N$. In particular,
\[
 \frac{2N(7-8/s)}{sv}
 \ \ge\ \frac{2}{5}\cdot\frac{18}{25}\cdot\frac{17}{3}
 =\frac{204}{125}>\frac32 .
\]
Lemma~\ref{step} now completes the induction.
\end{proof}

\noindent\textbf{Proof of Theorem~\ref{main}.}
Section 2 proves the first assertion. For the finite interval, $\mu(9,0)=2+1999\cdot510/9000<116$ and $\mu(10,0)>123$. Successive upper bounds for $s_4,\ldots,s_9$, rounding upwards to thousandths in \eqref{new}, are
\[
 8.334,\quad 10.294,\quad 12.072,\quad 13.735,\quad 15.318,\quad 16.841 .
\]
These are valid since $x+1+8/x$ increases for $x\ge6$. Thus $H_9(0)\ge2+2040/16.841>123$. Lemma~\ref{actual} gives depth ten throughout the interval, while Theorem~\ref{capacity} gives depth at most nine.

Finally $s_d\ge d+3$, whence
\[
 s_d=d+3+\sum_{j=3}^{d-1}\frac{8}{s_j}=d+O(\log d).
\]
In particular $H_d(0)\sim4\cdot2^d/d$. Comparing at consecutive depths gives
\[
 \lim_{d\to\infty}\frac{H_{d-1}(0)}{\mu(d,0)}=\frac{2}{1.999}>1 .
\]
For $d=\dm(0,m)$ we have $d\to\infty$ as $m\to\infty$. Eventually every such $m$ satisfies $m\le\mu(d,0)<H_{d-1}(0)$. Hence $\opt(m)\le d-1<D(m)$ for all sufficiently large $m$.\hfill$\square$

\sect{5}{Checks and scope}
For a bounded check, we constructed both gate lists at five lengths and obtained the following depths. Only the six-input row asserts the exact minimum for the alternative. Gate sharing is allowed throughout.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Inputs & 6 & 38 & 66 & 116 & 123\\
\midrule
Algorithm 3.1 & 4 & 8 & 9 & 10 & 10\\
Construction \eqref{new} & 3 & 7 & 8 & 9 & 9\\
\bottomrule
\end{tabular}
\end{center}
\noindent This result concerns unit depth with two-input AND and OR gates. It leaves the size and depth guarantees in \cite{BS} intact. It gives no minimum-area claim, no matching lower bound on capacity and no claim about physical delay. In particular it does not prescribe a mapping into an arbitrary cell library. The asymptotic comparison uses the exact printed constant $1.999$ and does not apply verbatim to a rule using $2$.

\newpage
\sect{6}{Verification and provenance}
\noindent\textbf{Formal statement.}
In the accompanying Lean~4 project, \texttt{Run} records the circuit returned by the published recursive choices. Thresholds use the integer inequality
\[
 1000dm+1999(n+2)\le2000d+1999\cdot2^d .
\]
The rule \texttt{First} also excludes every smaller positive depth. The last admissible odd element of $\{0,\ldots,m-1\}$ implements the prefix choice. Symmetric base trees are specified by their function and optimal height, allowing immaterial choices of wiring. The proof exhibits a concrete run and classifies every allowed run on six inputs. It proves that the output function is correct and that the depth is four.

The predicate \texttt{WireOK} describes the inputs and gates of a topologically indexed circuit. Each gate can reuse any earlier signals. The theorem \texttt{unroll} translates each signal to a formula of the same depth and function. The formal lower bound uses a pair of assignments for each of the six essential inputs, and \texttt{dag\_optimum} exhibits a matching circuit. The theorem \texttt{dag\_refutation} negates the universal depth claim. The first-failure comparison for smaller lengths and the general capacity and eventual separation proofs are mathematical arguments in this paper, outside the formalization.

\smallskip
\noindent\textbf{Exact independent checks.}
The short checker evaluates binary gate lists and a decision list on all $2^6$ assignments, including the dual comparison. The second checker constructs both circuits and uses reduced ordered binary decision diagrams. For each variable it interns the ordered pair of successors, dropping equal successors. Induction on the remaining variables gives a unique identifier for each function in this order. The target is constructed directly from the short-circuit semantics of the path. Switching the final gate of either circuit must change its identifier. These checks test the constructions. The infinite statement follows from the inequalities in Sections 3--4.

\smallskip
\noindent\textbf{Attribution.}
Daniel Cahill directed the research. OpenAI Codex developed the proofs, verification code and manuscript. This research note has not been peer reviewed. The counterexample concerns the published pseudocode. The difference from the reported comparison through 109 inputs does not identify which implementation produced those data. We make no claim of priority for the six-input circuit or its optimal depth.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\bibitem{BS} U. Brenner and A. Silvanus.
\href{https://doi.org/10.1016/j.tcs.2026.116167}{Faster linear-size And-Or Path and adder circuits}.
\textit{Theoretical Computer Science} \textbf{1084} (2026), 116167. See Sections 3.1--3.2 and the conclusion.
\bibitem{pre} U. Brenner and A. Silvanus.
\href{https://arxiv.org/pdf/2405.12765v2}{Faster Linear-Size And-Or Path and Adder Circuits}.
arXiv:2405.12765v2 (2024). See pp.~2--3, 10--11, 13 and 15.
\bibitem{exact} U. Brenner, A. Silvanus and J. Silvanus.
\href{https://doi.org/10.1016/j.dam.2021.12.007}{Constructing depth-optimum circuits for adders and And-Or paths}.
\textit{Discrete Applied Mathematics} \textbf{310} (2022), 10--31. See also \href{https://arxiv.org/pdf/2012.05550v1\#page=21}{arXiv:2012.05550v1, Table 3}, under A. Hermann.
\bibitem{gr} M. I. Grinchuk. Sharpening an upper bound on the adder and comparator depths.
\textit{Journal of Applied and Industrial Mathematics} \textbf{3} (2009), 61--67. English translation of the 2008 paper.
\end{thebibliography}\endgroup
\end{document}